\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,top=27mm,bottom=26mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,newtxtext,newtxmath,microtype,booktabs}
\usepackage{xcolor,array}
\definecolor{link}{HTML}{124E6B}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksdepth=3,
  pdfauthor={Chung Pang Mok and Satyabrat Sahoo},
  pdftitle={Beal's conjecture over ℚ(√5)}]{hyperref}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\N}{\mathrm N}

\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\file}[1]{{\small\texttt{#1}}}

\theoremstyle{definition}
\newtheorem{defn}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[1]
\begin{document}
\title{\large Beal's conjecture over \texorpdfstring{\(\mathbb Q(\sqrt5)\)}{Q(sqrt 5)}}
\author{Chung Pang Mok}
\address[Chung Pang Mok]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China}
\email{cpmok@simis.cn}
\author{Satyabrat Sahoo}
\address[Satyabrat Sahoo]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai 200433, China}
\email{sahoos@simis.cn}
\thanks{Satyabrat Sahoo is the corresponding author.}
\dedicatory{\upshape January 3, 2027}

\begin{abstract}
For all integers \(p,q,r\ge4\), we prove that the generalized Fermat
equation \(x^p+y^q=z^r\) has no nontrivial primitive solutions in
nonunits over \(\mathbb Q(\sqrt5)\). We first show that any such solution would satisfy
\(h(x^p:y^q:z^r)<43.656\) and \(\max\{p,q,r\}\le57\).
We derive the height bound from the spectral inequality in OpenAI's
Lean proof of Beal's conjecture and local calculations at the primes
above \(2\) and \(5\). We reduce the problem to \(93\) signatures,
which we treat by factorization and explicit congruence tests.
In particular, for two fifth powers we use the splitting of
\((X^5+Y^5)/(X+Y)\) into two quadratic forms over \(\mathbb Q(\sqrt5)\).
\end{abstract}
\vspace*{-10pt}
\maketitle
\thispagestyle{plain}
\vspace{-14pt}

\section{Introduction}\label{sec:intro}

In our earlier work~\cite[Theorem~1.2]{MS2} we proved that the
generalized Fermat equation
\begin{equation}\label{eq:beal}
                         x^p+y^q=z^r
\end{equation}
has no nontrivial primitive solutions in nonunits over
\(\mathbb Q(\sqrt2)\) for \(p,q,r\ge4\). We call \((p,q,r)\) the
\emph{signature} of \eqref{eq:beal}.

\begin{defn}
A solution in the ring of integers of a number field is called \emph{nontrivial} if \(xyz\ne0\) and
\emph{primitive} if \(x,y,z\) generate the unit ideal.
A \emph{primitive solution in nonunits} is a primitive solution
for which none of \(x,y,z\) is a unit.
\end{defn}

Does the same result hold over every real quadratic field?
Over \(\mathbb Q(\sqrt7)\) we have \(2^5+(\sqrt7)^4=3^4\).
The absolute norms \(4,7,9\) are pairwise coprime, so this is a
nontrivial primitive solution in nonunits of signature \((5,4,4)\).
In this article we consider \eqref{eq:beal} over \(\mathbb Q(\sqrt5)\).

\subsection{Main results}\label{sec:mainresults}
We now state the main result of this article.

\begin{theorem}\label{thm:main}
For all integers \(p,q,r\ge4\), the generalized Fermat equation
\[
                         x^p+y^q=z^r
\]
has no nontrivial primitive solutions in nonunits over
\(\mathbb Q(\sqrt5)\).
\end{theorem}

\begin{remark}[Necessity of non-unit and exponent bound 4]\label{rem:exponent-three}
  \leavevmode
  \begin{itemize}
    \item Put \(u=(1+\sqrt5)/2\). Since \(u(u-1)=1\), \(u\) is a
    unit. We have \(1+u=u^2\), so \(u^4+u^5=u^6\). Thus \((u,u,u)\)
    is a nontrivial primitive solution of signature \((4,5,6)\).
    This shows that the nonunit condition in
    Theorem~\ref{thm:main} is necessary.

    \item The lower bound \(4\) in Theorem~\ref{thm:main} cannot be
    replaced by \(3\). Over \(\mathbb Q(\sqrt5)\) we have
    \[
           \left(\frac{9+\sqrt5}{2}\right)^3+
           \left(\frac{9-\sqrt5}{2}\right)^3=6^3.
    \]
    The three bases \(x,y,z\) have norms \(19,19,36\), so they are
    nonzero nonunits. Since \(xy-3z=1\), they generate the unit ideal.
    This is a nontrivial primitive solution in nonunits of signature
    \((3,3,3)\).
  \end{itemize}
\end{remark}

If \(x,y,z\) are nonzero nonunits satisfying \eqref{eq:beal} with
\(p,q,r\ge4\), then they have a common prime divisor.

\begin{remark}
For a fixed signature, the units give rise to infinitely many
solutions as soon as there is one nontrivial solution. Put
\(l=\operatorname{lcm}(p,q,r)\). If \((x,y,z)\) is a solution of
\eqref{eq:beal}, then so is
\[
             \big(u^{kl/p}x,\ u^{kl/q}y,\ u^{kl/r}z\big)
                         \qquad(k\in\mathbb Z).
\]
The three principal ideals remain unchanged. For a fixed signature
with \(1/p+1/q+1/r<1\), the finiteness theorem of Darmon and
Granville~\cite[Theorem~2 and \S1.1]{DG} takes account of this
equivalence.
\end{remark}

\subsection{Proof strategy}
Suppose that \eqref{eq:beal} has a nontrivial primitive solution in
nonunits with \(p,q,r\ge4\). Put \(H=h(x^p:y^q:z^r)\), where \(h\)
is the absolute logarithmic projective height. Let \(\N\) denote
the norm from \(\mathbb Q(\sqrt5)\) to \(\mathbb Q\).

\begin{itemize}
  \item We first use the nonunit condition to relate the exponents
  to \(H\). Since \(2\) and \(3\) are inert, a nonzero nonunit in
  \(\mathbb Z[(1+\sqrt5)/2]\) has absolute norm at least four.
  Hence
  \[
                p\log 2\le\frac p2\log|\N(x)|\le H .
  \]
  The same bounds hold for \(q\) and \(r\) using \(y\) and \(z\).
  Thus an upper bound for \(H\) bounds all three exponents.

  \item To bound \(H\), we arrange the three powers, up to sign,
  as \(A=B+C\). In Section~\ref{sec:height} we choose \(A\) so that
  \[
                  \frac12\log|\N(A)|\ge H-\log u .
  \]
  As in~\cite{MS2}, we use the spectral inequality of~\cite{AH,B}
  and the comparison in~\cite{Li,GB}. We apply the inequality
  to the twelve points above \(-B/C\) in the construction
  of~\cite[\S3]{B} and average the results.

  \item We next compute the local contributions. The prime \(2\)
  is inert, so its residue field is \(\mathbb F_4\). The identity
  \(1+\bar u=\bar u^2\) shows that all three terms can be nonzero
  modulo \(2\). We treat this case and the contribution at the
  ramified prime above \(5\) in Section~\ref{sec:local}. This gives
  \(H<43.656\). We apply the height inequality to each power in
  turn to bound its norm. The resulting bounds give
  \(p,q,r\le57\).

  \item In Section~\ref{sec:red} we replace the exponents by
  divisors at least \(4\) and exclude several ranges. This leaves
  \(93\) reduced signatures up to permutation. We treat pairs of
  fourth powers and pairs of a fourth and a sixth power in
  Section~\ref{sec:quartic}. For two fifth powers we use
  \[
   \frac{X^5+Y^5}{X+Y}
     =(X^2-uXY+Y^2)(X^2-u'XY+Y^2),\qquad u'=1-u .
  \]
  Both quadratic forms are positive definite at each real place.
  This gives the bounds used in Section~\ref{sec:fifth}.

  \item For the remaining signatures the norm bounds leave a
  finite list of bases up to units. The two real embeddings then
  bound the relative powers of \(u\) that we need to check.
  In Section~\ref{sec:mixed} we use congruences at split primes
  to reduce the list further. In Section~\ref{sec:last}
  we require the same unit class modulo fourth powers to satisfy
  all the congruences. This leaves six pairs, each with a common
  prime ideal divisor.
\end{itemize}

\subsection*{Structure of the article}
Section~\ref{sec:height} sets up the spectral comparison, and
Section~\ref{sec:local} gives the local estimates and height bounds.
Section~\ref{sec:red} reduces the list of signatures.
Sections~\ref{sec:quartic}--\ref{sec:last} treat the remaining
cases and prove Theorem~\ref{thm:main}.
Section~\ref{sec:verification} describes how to reproduce the
finite calculations.

\section{Heights and the spectral inequality}\label{sec:height}

\subsection{The two real places}
Throughout the proof we put \(K=\Q(\sqrt5)\), \(\pi=\sqrt5\),
\(u=(1+\pi)/2\) and \(R=\OO_K=\Z[u]\). We write
\(\N=\N_{K/\Q}\). We denote the embeddings taking \(\pi\) to
\(\sqrt5\) and \(-\sqrt5\) by \(+\) and \(-\), respectively,
and write \(u\) also for its positive image.

The ring \(R\) is norm-Euclidean. Indeed, rounding the two
coefficients of an element of \(K\) in the basis \(1,u\) leaves
an error \(a+bu\) with \(|a|,|b|\le1/2\), whence
\[
               |\N(a+bu)|=|a^2+ab-b^2|\le3/4 .
\]
In particular, \(R\) is a principal ideal domain. We have
\(R^\times=\{\pm u^k:k\in\Z\}\). To see this, multiply a unit
by a sign and a power of \(u\) so that its first conjugate \(v\)
satisfies \(1\le v<u\). If \(v>1\), its other conjugate \(v'\)
satisfies \(|v-v'|\le v+1/v<\sqrt5\). Since \(v-v'\) is an
integral multiple of \(\sqrt5\), the unit is rational and hence
\(v=1\), a contradiction. Also \(T^2-T-1\) is irreducible modulo
\(2\) and \(3\). Thus both primes are inert and every nonzero
nonunit in \(R\) has absolute norm at least four.

Suppose that \eqref{eq:beal} has a nontrivial primitive solution
in nonunits with \(p,q,r\ge4\). A prime ideal dividing
two bases divides the third. Thus the three principal ideals are
pairwise coprime. Write \(A=B+C\) for any signed rearrangement of
the powers. We call \(A\) the measured term. At each real embedding
\(\sigma\) put \(M_\sigma=\max\{|\sigma A|,|\sigma B|,|\sigma C|\}\).
By primitivity the absolute logarithmic projective height and the
term heights are
\[
 H=h(A:B:C)=\tfrac12\log(M_+M_-),\qquad
 L_T=\tfrac12\log|\N(T)|\quad(T=A,B,C).
\]

\begin{lemma}\label{lem:common}
We have \(L_T\le H\) for all three terms. For some choice of \(A\)
we have \(L_A\ge H-\log u\).
\end{lemma}
\begin{proof}
If one term is largest in magnitude at both places it gives equality.
Otherwise divide each row of magnitudes by its maximum. Since at each
real place the largest magnitude equals the sum of the other two,
the rows after a common permutation are
\((1,a,1-a)\) and \((b,1,1-b)\). Their column products
\(b,a,(1-a)(1-b)\) are the numbers \(\exp(2L_T-2H)\). At least
one is at least \(u^{-2}\), since \((1-u^{-2})^2=u^{-2}\).
\end{proof}
\subsection{The twelve points}
Let \(i^2=-1\), let \(\zeta\) be a primitive third root of unity and
put \(\rho=\zeta-\zeta^2\), so that \(\rho^2=-3\).
Following~\cite[\S3]{B}, we consider
\begin{equation}\label{eq:cover}
 t^4=-B/C,\qquad U^3=i\frac{1+t}{1-t},\qquad
 L(U)=(1-U,\zeta-\zeta^2 U),\qquad P_U=[L(U)].
\end{equation}
There are four choices for \(t\) and three choices for \(U\) for
each \(t\). Indeed \(t^4\ne0,1\), since \(ABC\ne0\).
In particular \(t\notin\{0,\pm1,\pm i\}\), \(U\ne0\) and \(U^3\ne\pm1\).

The following observation allows us to use a comparison proved
in the course of the work on Beal's equation over the Gaussian
integers~\cite{Li,GB}. In that comparison one needs to restrict
the possible residue classes of a prime from the action of its
Frobenius on a point. We give the argument over \(K\), since the
quotient \(-B/C\) need not be rational.

\begin{lemma}\label{lem:split}
Put \(s=(\zeta-\zeta^2 U)/(1-U)\). Then \(\Q(s)\) contains
a square root of one of \(-3,5,3,15\). In particular \(P_U\) is
not rational. Let \(E/\Q\) be a finite Galois extension containing
the data in \eqref{eq:cover} and a primitive \(60\)th root of unity.
For each conjugate \(s'\) of \(s\), there is a set of eight classes
in \((\Z/60\Z)^\times\) which contains \(\ell\bmod60\) whenever
\(v\mid\ell\) is unramified, \(\ell>5\) and \(\Frob_v(s)=s'\).
\end{lemma}
\begin{proof}
Write \(V=U^3\), \(f=-1-2s\), \(z_0=s^2+s+1\), and put
\[
              c=\frac{f(f^2-z_0)(f^2-3z_0)}{z_0^3}.
\]
If \(a=\zeta-s\) and \(b=\zeta^2-s\), then \(a=Ub\),
\(a-b=\rho\), \(a+b=f\) and \(ab=z_0\ne0\).
Factoring \(a^6-b^6\) gives
\[
     \rho c=V-V^{-1}=2i\,\frac{1+t^2}{1-t^2}.
\]
Thus \(c\ne0\). A second application of the same change of
variable gives
\[
   e=\frac{-3c^2-4}{4c}=i\rho\,\frac{1+t^4}{1-t^4}.
\]
Both \(c\) and \(e\) belong to \(\Q(s)\). Write
\((1+t^4)/(1-t^4)=a_0+b_0\pi\) with \(a_0,b_0\in\Q\).
If \(a_0b_0\ne0\), then
\[
                 \pi=\frac{e^2-3(a_0^2+5b_0^2)}{6a_0 b_0}.
\]
If \(b_0=0\) and \(a_0\ne0\), then \((e/a_0)^2=3\). If \(a_0=0\)
and \(b_0\ne0\), then \((e/b_0)^2=15\). Finally, if \(e=0\),
then \((3c/2)^2=-3\).

Let \(\xi\) denote the square root obtained above. Each of these
quadratic fields is contained in \(\Q(\zeta_{60})\).
For \(s'=\tau s\), take the classes \(a\) for which the automorphism
\(\zeta_{60}\mapsto\zeta_{60}^a\) sends \(\xi\) to \(\tau\xi\).
This is independent of the choice of \(\tau\), as \(\xi\in\Q(s)\).
Restriction to \(\Q(\xi)\) is surjective, so there are eight such
classes. The assertion now follows from the action of arithmetic
Frobenius on \(\zeta_{60}\).
\end{proof}

\subsection{Local coordinates}
Fix a finite Galois extension \(E/\Q\) containing \(K\), all the
points above, \(\sqrt2\) and the roots of unity of order \(60\). We may enlarge
\(E\) whenever necessary. At a finite place \(v\mid\ell\) put
\[
             v(\ell)=1,\qquad
             n_v=\frac{[E_v:\Q_\ell]}{[E:\Q]} .
\]
We use the same letter for the extension of the valuation to
\(\mathbb C_\ell\) and put \(v(0)=+\infty\).
For a row \(y=(y_0,y_1)\ne0\) we use the norm and height
\begin{align*}
  \norm{y}^2&=\frac{|y_0|^2+|y_1|^2+|y_0+y_1|^2}{\sqrt3},\\
  h_G([y])&=\frac1{[E:\Q]}\sum_{\sigma:E\hookrightarrow\mathbb C}
        \log\norm{\sigma y}
        -\sum_{\ell}\sum_{v\mid\ell}n_v\min_j v(y_j)\log\ell.
\end{align*}
The Gram matrix has determinant one. The product formula gives
independence of the choice of \(y\).

Complete a primitive row \(\alpha\in\Z^2\) to a basis
\((\alpha,\beta)\) of determinant one. If \(P=[y]\) and
\(\det(y,\beta)\ne0\), write
\[
             y=\det(y,\beta)(\alpha+s_v\beta),\qquad
             s_v=\frac{\det(\alpha,y)}{\det(y,\beta)}.
\]
We choose this basis so that \(v(s_v)\ge0\). When we use a positive
weight, \(\alpha\) represents one of the six points \(P_\omega\)
with \(\omega^6=1\). We say that the point has type \(j\) if
\(\omega^3=(-1)^j\), \(j=0,1\). Up to sign the primitive rows and
their heights \(S_j=\log\norm{\alpha}\) are
\[
\begin{array}{ccl}
 j&\alpha&S_j\\ \midrule
 0&(0,1),\ (1,0),\ (1,-1)&\tfrac14\log(4/3)\\
 1&(2,-1),\ (1,-2),\ (1,1)&\tfrac14\log12 .
\end{array}
\]
We call the flags of type \(0\) short and those of type \(1\) long.
At weight zero we allow any integral coordinate as above.

We recall the first order estimates in the form used in~\cite{GB}.
Consider any map \(\partial:\overline{\Q}_\ell\longrightarrow\mathbb C_\ell\)
such that
\begin{align}
 v\big(\partial(a+b)-\partial a-\partial b\big)&\ge\min\{v(a),v(b)\},
 \notag\\
 v\big(\partial(ab)-a\partial b-b\partial a\big)&\ge v(a)+v(b).
 \label{eq:jet}
\end{align}
For \(a\ne0\) put \(\partial\log a=\partial a/a\).
\begin{lemma}\label{lem:derivative}
For every \(\partial\) satisfying \eqref{eq:jet} the logarithmic
derivative rules for products, quotients and integral powers hold
modulo \(\OO_{\mathbb C_\ell}\). If \(P\in\Z[X_1,\ldots,X_k]\) and
\(P(a_1,\ldots,a_k)=0\) with all \(a_j\) integral, then
\[
            \sum_{j=1}^k\frac{\partial P}{\partial X_j}
                       (a_1,\ldots,a_k)\,\partial a_j
                       \in\OO_{\mathbb C_\ell}.
\]
\end{lemma}
\begin{proof}
Taking \(a=b=0\) and then \(a=b=1\) in the product rule gives
\(\partial0=0\) and \(v(\partial1)\ge0\). The sum rule gives
integrality for the derivative of every integer. Dividing the
second relation in \eqref{eq:jet} by \(ab\ne0\) and applying it also
to \(a\cdot a^{-1}\) proves the logarithmic rules. For the last
assertion we apply both relations successively to the monomials
and their sum. Since all arguments are integral, every error
term is integral.
\end{proof}

\subsection{The spectral comparison}

We use just the profile of order two on \([1,4)\). Its mass is
\(R_0=2\int_1^4 dz/z^2=3/2\). We give the precise form of the
comparison since we shall use different weights at the primes above
\(2\) and \(3\). Write
\[
  \Phi_X=\frac{69\log2-7\log3-15\log5
       -9(\gamma_{\rm E}+\log(2\pi_{\rm circ}))}{18},
\]
where \(\gamma_{\rm E}\) is Euler's constant and \(\pi_{\rm circ}\)
denotes the circle constant.

\begin{proposition}\label{prop:localtest}
Fix one of the points \(P_U\) in \eqref{eq:cover}. At each \(v\mid\ell\)
choose an integral coordinate \(s_v\) as above and real numbers
\(c\ge0\), \(d\le c\) such that
\[
           v(s_v)\ge c,\qquad v(\partial s_v)\ge d
\]
for every \(\partial\) satisfying \eqref{eq:jet}. We may take for
\(g_v\) any lower bound for one of the following quantities.
\begin{enumerate}
\item[\upshape(i)] At a flag of type \(j\), with \(w\ge0\), take
\begin{equation}\label{eq:gain}
 J_j(c,d,w)=\frac23\left(\int_1^4
              \min\{wz,d,2c-wz\}\frac{dz}{z^2}-S_jw\right).
\end{equation}
For \(w=0\) we may use any of the integral coordinates.
\item[\upshape(ii)] If \(\ell=2,\ w=0\) and \(d=-b\le0\), take
\(\mathcal O_2(b)=\min\{0,1/3-b/2\}\).
\item[\upshape(iii)] If \(\ell=3,\ w=0\) and \(d=-1/2\), take
\(-5/36\).
\end{enumerate}
Suppose that the \(g_v\) and weights vanish outside a finite set.
Then
\begin{equation}\label{eq:spectral}
 \sum_\ell\sum_{v\mid\ell}n_v g_v\log\ell
               \le h_G(P_U)+\Phi_X,\qquad \Phi_X<-0.31891 .
\end{equation}
\end{proposition}

\begin{proof}
We give the deduction from the order two comparison of~\cite{GB}
with the change in its splitting hypothesis made in~\cite{Data}.
We spell out this change, the normalizations and the passage to
arbitrarily small error. The comparison for the three local tests
is all that we use from the spectral theory of~\cite{AH,B}.

Put \(y=L(U)\). In the notation of~\cite{GB}, the local condition
\(\mathrm{Quote}(X,y,v,g_v\log\ell)\) requires a nonzero pivot
\(\det(y,\beta)\), the two bounds on the slope in the statement and
one of the three estimates for \(g_v\). Indeed, the local value in
this condition is divided by \(\log\ell\). The valuation predicate
\file{JBound} in \file{JetsPart01.lean} quantifies over precisely
the maps \eqref{eq:jet}, since \(|x|_\ell=\ell^{-v(x)}\).
The determinant-one matrix with rows \(\alpha,\beta\) defines a
\file{Flag} with its auxiliary parameters set to zero. Its pivot
and slope are the determinants above and its penalty in
\file{Window.lean} is \(\log\norm{\alpha}\). The first estimate is
the isolated integral of~\cite[\S4]{B}, with \(z=\exp(t)\).
For the other two estimates the contribution from
two frequencies in ratio \(\ell\), at weight zero and with
\(d=-b\), is bounded below by
\[
        P_\ell(b)=\min\{0,(2-(\ell+1)b)/\ell\}
\]
before integration and division by \(R_0\), as in~\cite[Lemma~5.2]{B}.
At \(2\) the lower frequencies have measure \(1/2\) for \(dz/z^2\).
At \(3\) the paired lower frequencies have measure \(1/4\), and
\([4/3,3)\) has measure \(5/12\). The two bounds are therefore
\[
       \frac{P_2(b)}{2R_0}=\mathcal O_2(b),\qquad
       \frac{P_3(1/2)/4-(5/12)(1/2)}{R_0}=-\frac5{36}.
\]
These are precisely the alternatives in \file{SmallPrimes.lean}
of~\cite{GB}. In particular one takes a single choice at each place.

The global input we use is the following consequence of
\file{Realization.suffices\_bound} and \file{Completion.mark\_bound}
in the modified development. For each integer \(D\ge1\) and
\(\varepsilon>0\) there is a prime \(M\) with the following property.
Let \(F/\Q\) be a totally imaginary Galois extension of degree at
most \(DM\) containing a primitive \(M\)th root of unity, a primitive
third root of unity and a square root of \(2\). Let the first
coordinate of \(y\) be nonzero, and suppose that its slope is
irrational and satisfies the following condition. For some
integer \(m\), to each conjugate of the slope we can attach at most
\(\varphi(m)/2\) invertible classes modulo \(m\), containing the
class of \(\ell\) for the Frobenius image of the slope at all but
finitely many places \(v\mid\ell\). For the local estimates above,
the comparison gives
\begin{equation}\label{eq:epsilon}
   \sum_{\ell}\sum_{v\mid\ell}n_v g_v\log\ell
          \le \tfrac12\mathrm{ht}(\mathrm{hex},y)+\Phi_X+\varepsilon .
\end{equation}
Here the height in \file{Window.lean} uses the logarithm of the
squared norm, so that its half is \(h_G([y])\).

In the original comparison a prescribed rational function of the
slope was used to produce a quadratic element. In the notation of
Lemma~\ref{lem:split}, when \(a_0b_0\ne0\) the square of \(e\)
is irrational, and so is the square of \(c\). Indeed \(c^2\in\Q\)
would give \(e^2\in\Q\). Instead we use the residue classes of
Lemma~\ref{lem:split} directly. In \file{Neutral.lean} the deduction
of the classes from the prescribed function is replaced by the
classes themselves. The estimate for each set of classes in
\file{ShortRows.lean} uses only the bound on its cardinality.
The exceptional places are added to the finite set used in that
estimate. The local conditions in \eqref{eq:epsilon} are still
imposed at every finite place. The two other changes, in
\file{GraphTest.lean} and \file{ClosePrime.lean}, pass this
hypothesis to the comparison. The cube root of unity and
\(\sqrt2\) used in the archimedean argument are retained.
In \file{CheckFive.lean}, \file{XMarkFive.ready} implements
Lemma~\ref{lem:split} and supplies the modified splitting hypothesis.
In particular the auxiliary square root of \(2\) is separate from
\(\pi=\sqrt5\). The theorem \file{numericFive} applies to
\file{AvailableFive}, whose quantifier over all primes \(M\) is
discharged below by adjoining an \(M\)th root of unity.

For the constant, put \(f(x)=x\log x\) and
\(\Gamma=\gamma_{\rm E}+\log(2\pi_{\rm circ})\).
The diagonal and reflected terms of~\cite[\S4.2]{B} are
\[
 \begin{aligned}
 C_P&=2\{f(1)-f(1/4)-f(3/4)-(3/4)\Gamma\},\\
 D_+&=f(2)-2f(5/4)+f(1/2).
 \end{aligned}
\]
The only scalar contacts come from \(\ell=2,3\), with values
\(C_\ell=4(\ell^{-1}-1/4)\log\ell\). Write \(C_\ell=0\) otherwise
and put \(C^0=\log2+(\log3)/3\).

We explain how stability enters the comparison. Write \(\ell_v\)
for the residue characteristic at \(v\). For each local
test, \file{Column.one\_charge} in~\cite{GB} supplies a flag
\(\alpha_v\) and a weight \(w_v\) for the local value
\(R_0g_v\log\ell_v-C_{\ell_v}/2\). The weights may be taken
to vanish almost everywhere, as in \file{Completion.mark\_bound}.
Put
\[
 W=\sum_v n_vw_v\log\ell_v,\qquad
 W_\alpha=\sum_{v:\,\alpha_v=\pm\alpha}n_vw_v\log\ell_v .
\]
If
\(2W_\alpha-W<R_0\) for every primitive row \(\alpha\), apply
\file{Realization.suffices\_bound} with error \(R_0\varepsilon\)
to these local values. This gives
\[
 R_0\sum_v n_vg_v\log\ell_v-\frac{C^0}2
      \le R_0 h_G(P_U)+\frac{C_P+D_+}2+R_0\varepsilon .
\]
Since \((C_P+D_++C^0)/(2R_0)=\Phi_X\), we obtain \eqref{eq:epsilon}.

Suppose now that \(2W_\alpha-W\ge R_0\) for some \(\alpha\).
Write \(S=\log\norm{\alpha}\), and let
\(c_v=\big(v(\det(\alpha,y))-\min_j v(y_j)\big)\log\ell_v\).
The determinant is nonzero by Lemma~\ref{lem:split}. The product
formula and Hadamard's inequality for the determinant one metric give
\(\sum_v n_v c_v\le h_G(P_U)+S\).
Let \(\epsilon_v=1\) if \(\alpha_v=\pm\alpha\) and \(-1\) otherwise.
The single column estimate \file{Mass.column\_bound} in
\file{Stability.lean} of~\cite{GB} gives
\[
 R_0 g_v\log\ell_v
 \le C_{\ell_v}+R_0c_v-(\log4+S)\epsilon_v w_v\log\ell_v .
\]
Since \(S\ge0\), summation gives
\[
       \sum_v n_vg_v\log\ell_v
       \le h_G(P_U)+C^0/R_0-\log4
       < h_G(P_U)-0.6800 .
\]
This proves the required estimate also at equality.

Take \(D=[E:\Q]\) and \(F=E(\zeta_M)\). Then
\([F:\Q]\le D(M-1)\), and Lemma~\ref{lem:split} applies over \(F\).
Above each place of \(E\) retain the same coordinate and the
same gain. Any two choices of local embedding inducing this place
differ by an automorphism over \(\Q_\ell\). Conjugation by this
automorphism preserves \eqref{eq:jet}, so the local bounds hold
for either choice. The sum of the local degrees \(n_v\) above a place
equals its original weight, and the absolute height is unchanged.
Thus both quantities to be compared are independent of \(M\).
Letting \(\varepsilon\) tend to zero in \eqref{eq:epsilon} gives
\eqref{eq:spectral}. The strict upper bound on \(\Phi_X\) is checked
both in the Lean comparison and by the rational estimates in
\file{integrals.py} of~\cite{Data}.
\end{proof}

\subsection{Averaging over the fibre}
For each fixed embedding, a bar denotes the mean over the twelve
choices in \eqref{eq:cover}. At a finite place \(v\mid\ell\) put
\[
 \delta_v=
 \begin{cases}
  \dfrac{\min\{v(1+t),v(1-t)\}-\min\{0,v(t)\}}3&\ell=2,\\[5pt]
  \min\{1/2,\max\{0,v(1-U)\}\}&\ell=3,\\
  0&\ell>3 .
 \end{cases}
\]
We make a choice of \(g_v\) in Proposition~\ref{prop:localtest}
for each \(P_U\). For a real number \(g>0\) write
\[
                \lambda_v=g\,v(A)-\overline{g_v+\delta_v}.
\]
We shall refer to \(\lambda_v\) as the loss at \(v\) for the
rate \(g\).

\begin{proposition}\label{prop:height}
For any choice of the measured term \(A\) we have
\begin{equation}\label{eq:height}
   gL_A<\frac H{12}+0.368+\frac14\log3-0.31891+
           \sum_\ell\sum_{v\mid\ell}n_v\lambda_v\log\ell .
\end{equation}
\end{proposition}

\begin{proof}
We give the averaging argument of~\cite[(4.6)]{B} for the two
real places of \(K\). Choose \(\mu\) with \(\mu^3=1-t\) and use
the row \(\mu L(U)\). Since
\(\zeta-\zeta^2U=\zeta^2(1-U)+\rho\), the minimum valuation
of its two entries is
\[
     \frac{v(1-t)}3+\min\{v(1-U),v(\rho)\}
       =\frac13\min\{0,v(t)\}+\delta_v
       =-\frac{v(C)}{12}+\delta_v .
\]
For the first equality use \(3v(U)=v(1+t)-v(1-t)\) and
\(v(\rho)=v(3)/2\). At odd primes the minimum of \(v(1+t)\) and
\(v(1-t)\) is \(\min\{0,v(t)\}\). The last equality follows
from the coprimality of \(B,C\).

At an infinite place the coefficient rows of \(L(U)\) are
orthogonal and have squared norm \(\sqrt3\). Thus
\[
        \norm{\mu L(U)}^2=\sqrt3\left(|1+t|^{2/3}+|1-t|^{2/3}\right).
\]
The term from \(C\) at the finite places contributes \(L_C/12\).
We distribute this contribution over the two real places of \(K\).
For either embedding \(\sigma\), write
\[
           (a,b,c)=\frac{1}{M_\sigma}
                (|\sigma A|,|\sigma B|,|\sigma C|).
\]
After taking out \(\log M_\sigma/12+(\log3)/4\), the contribution
at this embedding is the mean of
\(\tfrac12\log\big(c^{1/6}(|1+t|^{2/3}+|1-t|^{2/3})\big)\).
For each extension of \(\sigma\) to \(E\), the four values of \(t\)
run through all fourth roots of \(-\sigma B/\sigma C\), each with
three choices of \(U\). The expression for the norm is independent
of the choice of cube root and of the images of \(i\) and \(\zeta\).
Thus we may take the average over the whole fibre even when the
twelve points form more than one Galois orbit.

Let \(Z(w)\) be the positive root of
\(Z^3-3wZ=2(\sqrt b+\sqrt c)\). Cubing the quantity inside the
logarithm gives this equation with \(w=(c|1-t^2|^2)^{1/3}\).
The two values of \(c|1-t^2|^2\), counted with multiplicity, have
sum \(2(b+c)\) and product \(a^2\). Thus the mean in question is
\[
       \frac14\log\big(Z(x_+^{1/3})Z(x_-^{1/3})\big),
       \qquad x_\pm=b+c\pm\sqrt{(b+c)^2-a^2}.
\]
Since the three numbers are real before taking absolute values,
the largest magnitude is the sum of the other two.
We recall the estimate in~\cite[Lemma~7.2]{B}.
If \(a=1\), then \(x_+=x_-=1\) and \(Z(1)<2.087\), since
\(2(\sqrt b+\sqrt c)\le2\sqrt2\). Otherwise
\(\{b,c\}=\{1,v_0^4\}\), where \(v_0=(1-a)^{1/4}\).
The two roots are \(2(1+v_0^2)^{1/3}\) and
\((1+v_0)^{2/3}+(1-v_0)^{2/3}\), as is seen by cubing.
Put
\[
      h_0=\left(\frac{1-v_0}{1+v_0}\right)^{1/3},\qquad
      w=\frac{h_0}{1+h_0^2},\qquad d=1-3w^2+2w^3.
\]
The cube of the product of the two roots is
\(64(1-3w^2)/d^2<80\). Indeed,
\[
 5d^2-4(1-3w^2)
   =5(d-2/3)^2+\frac49\big((30w+6)(w-2/5)^2+1/25\big)>0 .
\]
In both cases the mean is less than \(0.368\). Consequently
\[
     \overline{h_G(P_U)}
       <\frac H{12}+\frac14\log3+0.368
        -\sum_\ell\sum_{v\mid\ell}n_v\overline{\delta_v}\log\ell .
\]
Averaging \eqref{eq:spectral} and using
\(\sum_\ell\sum_{v\mid\ell}n_v v(A)\log\ell=L_A\)
now gives \eqref{eq:height}.
\end{proof}
\section{Local estimates and height bounds}\label{sec:local}

We first keep the choice of \(A\) arbitrary. This will enable us to
bound the norms of the three terms separately. If the exponent of
\(A\) is at least \(h\), where \(4\le h\le7\), we take \(g=g_h\) in
\eqref{eq:height}, with
\begin{equation}\label{eq:localrates}
 (g_4,g_5,g_6,g_7)=(0.10729,0.11056,0.11230,0.11337).
\end{equation}
We use the local calculations of~\cite[\S\S5--6]{B}
and the coordinate choices of~\cite{MS2}. For \(h\ge7\) put
\(g_h=(7g_7+(h-7)T_X)/h\), where \(T_X=0.1162675\).
The estimates at unramified odd primes for \(h>7\) follow by
interpolation as explained below.

\subsection{The choice of coordinates}

Fix \(v\mid\ell\), where \(\ell\) is a rational prime. In the
applications of Proposition~\ref{prop:localtest}, all the estimates
below hold for every \(\partial\) as in Lemma~\ref{lem:derivative}.
We write \(\partial\log a=(\partial a)/a\) for \(a\ne0\). The
logarithmic rules for products and quotients hold modulo integral
elements. In particular, if \(v(\partial\log a)\ge-b\) for some
\(b\ge0\), then \(v(\partial a)\ge v(a)-b\), even when the latter
bound is positive.

At weight zero, take \(V=U\) or \(1/U\) so that \(v(V)\ge0\).
We use the row \(L(V)\) or \(V L(1/V)\), respectively. If \(\ell\ne3\),
the coefficient matrix has determinant \(\rho=\zeta-\zeta^2\), up to
sign, which is a unit. Also \(\partial\zeta\) is integral by the
relation \(\zeta^2+\zeta+1=0\). One of the two entries of the row
is a unit. Dividing the other entry by this one and choosing the
sign to give a basis of determinant one, we obtain a parameter \(s\)
with
\[
 v(s)\ge0,\qquad v(\partial s)\ge\min\{0,v(\partial V)\}.
\]
At \(\ell=3\), we have \(v(\rho)=1/2\) and
\(v(\partial\zeta)\ge-1/2\), since \(2\zeta+1=\rho\).
If \(V\) does not reduce to \(1\), the first entry is a unit.
The ratio of the second entry to the first is
\[
 \zeta^2+\frac{\rho}{1-V}\quad\text{or}\quad
 \zeta+\frac{\rho}{V-1},
\]
respectively. Applying the quotient rule with a unit denominator
and using \(v(\partial\rho)\ge-1/2\), we get
\begin{equation}\label{eq:threechart}
             v(\partial s)\ge\min\{-1/2,v(\partial V)+1/2\}.
\end{equation}

For the chart at a flag write \(L(\omega)=k\alpha\), where
\(\omega^6=1\) and \(\alpha\) is a primitive integral row. Choose
\(\beta\) with \(\det(\alpha,\beta)=1\). Put
\(P=\det(L(U),\beta)\) and \(\kappa=\det((-1,-\zeta^2),\beta)\).
Taking determinants gives
\begin{equation}\label{eq:flagformula}
 P=k+\kappa(U-\omega),\qquad
 s=\frac{\det(\alpha,L(U))}{P}=\frac{\rho(U-\omega)}{kP}.
\end{equation}
Here \(f=v(k)\) is zero except at \(3\) on a short flag, where
\(f=1/2\), by the content of \(L(\omega)\). We shall use this
formula when \(v(U-\omega)>f\), so that \(v(P)=f\). By choosing
an entry of \(\alpha\) which is a unit at \(v\), we see that
\(\partial k\) and \(\partial\kappa\) are integral away from \(3\)
and have valuations at least \(-1/2\) at \(3\).

\subsection{Increments}

Write \(J_j(c,d,w)\) for the isolated gain in \eqref{eq:gain} at a flag of height \(S_j\).
We use \(j=0\) for a short flag and \(j=1\) for a long flag. If
\(w>0\) and
\[
                  1\le d/w\le(2c-d)/w\le4,
\]
the three successive values of the integrand before multiplication
by \(dz/z^2\) are \(wz,d,2c-wz\). Integrating gives
\begin{equation}\label{eq:localintegral}
 J_j(c,d,w)=\frac23\left[
 w\left(2+\log\frac{d(2c-d)}{4w^2}-S_j\right)-\frac c2\right].
\end{equation}
This includes the case \(c=d\), in which the middle interval has
length zero.

Put \(a_0=0.48\), \(a_1=0.37\) and \(T_X=0.1162675\). For \(b\ge0\)
we have
\begin{equation}\label{eq:localincrement}
 J_j(c+b,d+b,w+a_jb)\ge J_j(c,d,w)+bJ_j(1,1,a_j).
\end{equation}
Indeed the minimum of linear forms is superadditive and the flag
charge is linear. By \eqref{eq:localintegral},
\[
 J_0(1,1,a_0)>0.309778,\qquad J_1(1,1,a_1)>0.155309.
\]
Thus, when each flag type accounts for a quarter of the fibre,
the increase in the mean is at least \(bT_X\).
Notice that \(T_X>g_h>1/12\) for each \(h\) in \eqref{eq:localrates}.

\subsection{Unramified odd primes}

\begin{lemma}\label{lem:oddloss}
Let \(v\mid\ell\) with \(\ell\) odd and \(\ell\ne5\), and let the exponent of \(A\)
be at least \(h\), where \(4\le h\le7\). At rate \(g_h\) we may take
\[
 \lambda_v\le
 \begin{cases}
   0&\text{if }\ell>3,\\
   5/36&\text{if }\ell=3.
 \end{cases}
\]
If \(v(A)=m>0\), the same bounds hold on increasing the target
\(mg_h\) to \(hg_h+(m-h)T_X\).
\end{lemma}

\begin{proof}
Since \(\ell\) is unramified in \(K\), every positive valuation of
a term is at least four. The equations for \(\pi=\sqrt5\) and \(i\)
give integral \(\partial\pi\) and \(\partial i\). Each element of
\(K\) integral at \(v\) is a quotient of elements of \(\Z[u]\), where \(u=(1+\pi)/2\),
with unit denominator. It therefore has integral derivative.
Writing \(x=\ell^n a\) with \(a\) a unit at \(v\) gives
\[
             v(\partial\log x)\ge-1\qquad(x\in K^\times).
\]

Suppose first that \(v(A)=0\). If \(B,C\) are units, then \(t\)
is a unit and \(t^4\not\equiv1\) in the residue field. Thus \(t\)
avoids \(1,-1,i,-i\) on reduction. The equation for \(t\) gives
integral \(\partial t\), and \(U^3=i(1+t)/(1-t)\) is a unit with
integral derivative. If one of \(B,C\) has valuation \(m>0\), take
\(T=t\) or \(1/t\), respectively. Then \(v(T)=m/4\) and \(T^4\in K\).
Since \(4\) is a unit,
\[
              v(\partial T)\ge m/4-1\ge0.
\]
In this case \(U^3=\pm i(1+T)/(1-T)\) is again a unit with integral
derivative. For \(\ell>3\) this gives integral \(\partial U\) and
the isolated test at weight zero gives \(g_v=0\).

At \(3\) the residue field of \(K\) is \(\F_9\). When \(t\) is a
unit, \(U^3\equiv1\) would imply \(t\equiv-i\), which we have
excluded. In the other case \(U^3\) reduces to \(\pm i\).
Thus \(U\) does not reduce to \(1\). Since \(v(\partial U)\ge-1\),
\eqref{eq:threechart} gives \(v(\partial s)\ge-1/2\).
The paired test at weight zero gives \(g_v\ge-5/36\). In both
cases \(\delta_v=0\).

Suppose now that \(v(A)=m>0\). Then \(m\ge h\) and
\(t^4-1=-A/C\). The four roots of \(X^4-1\) are distinct on
reduction. For each \(a\in\{1,-1,i,-i\}\) there is one \(t\) with
\(v(t-a)=m\). Since \(\partial t\) is integral, the other three
factors of \(t^4-1\) are units with integral derivatives. The
logarithmic rule gives \(v(\partial\log(t-a))\ge-1\).
For \(a=1,-1\) choose \(V=1/U,U\), respectively. Then
\[
       v(V)=m/3,\qquad v(\partial V)\ge m/3-1-v(3).
\]
These branches account for half of the fibre. In the coordinate
charts above we obtain \(g_v=0\) for \(\ell>3\) and \(g_v\ge-5/36\)
for \(\ell=3\), with \(\delta_v=0\).

For \(a=\epsilon i\), where \(\epsilon=\pm1\), we have
\[
 U^3+\epsilon=(i-\epsilon)\frac{t-\epsilon i}{1-t}.
\]
The right hand side has valuation \(m\) and logarithmic derivative
of valuation at least \(-1\). If \(\ell>3\), the three roots of
\(\omega^3=-\epsilon\) are distinct on reduction. Exactly one
satisfies \(v(U-\omega)=m\). The other two factors of
\(U^3+\epsilon\) are units with integral derivatives, since
\(\partial U\) is integral. Hence \(v(\partial\log(U-\omega))\ge-1\).
In \eqref{eq:flagformula} the factors \(\rho,k,P\) are units with
integral derivatives, so we may take
\[
                   c=m,\qquad d=m-1,\qquad \delta_v=0 .
\]

It remains to consider these two branches at \(3\). Write
\(\eta=-\epsilon=(-1)^j\) and \((\eta U)^3=1+q_0\). Thus
\(v(q_0)=m\) and \(v(\partial\log q_0)\ge-1\).
As in~\cite[Lemma~6.3]{B}, we solve
\[
             X^3-\rho X^2-X=q_0/\rho^3 .
\]
The reduction has derivative \(-1\). The root lifting \(0\) has
valuation \(m-3/2\), since \(X^2-\rho X-1\) is a unit there.
The three cube roots are \(U=\omega(1+\rho X)\) with
\(\omega^3=\eta\). In particular \(v(U-\omega)=m-1\).

To bound the derivative, note that \(v(\partial\log\rho)\ge-1\).
The right hand side of the equation for \(X\) has integral
derivative, since its valuation is \(m-3/2\) and the valuation
of its logarithmic derivative is at least \(-1\).
The polynomial rule gives \(v(\partial X)\ge-1/2\). The unit
\(X^2-\rho X-1\) has derivative of valuation at least \(-1/2\),
so factoring out \(X\) gives \(v(\partial\log X)\ge-1\).
It follows from \(U-\omega=\omega\rho X\) that
\(v(\partial\log(U-\omega))\ge-1\).
In \eqref{eq:flagformula} we have \(v(k)=v(P)=f=(1-j)/2\).
Both \(\partial k\) and \(\partial P\) have valuation at least
\(-1/2\), so their logarithmic derivatives have valuation at least
\(-1\). We obtain
\[
 c=m-\tfrac12-2f=m-\tfrac32+j,\qquad
 d=c-1,\qquad \delta_v=f .
\]

Each of the two flag types occurs on a quarter of the fibre.
Start at \(m=h\), using \(c=h\) for \(\ell>3\) and
\(c=h-3/2+j\) for \(\ell=3\), with \(d=c-1\) in both cases.
The last two columns below give strict lower bounds for
\(J_j=J_j(c,d,w_j)\) before the content correction.
\[
\begin{array}{cc|cc|cc}
 h&\ell&w_0&w_1&J_0&J_1\\ \hline
 4&>3&1.87&1.42&1.157454&0.559256\\
 4&3 &1.1&1.21&0.640221&0.472162\\
 5&>3&2.363&1.795&1.483960&0.727292\\
 5&3 &1.618&1.608&0.990420&0.644008\\
 6&>3&2.85&2.17&1.804740&0.890970\\
 6&3 &2.12&1.98&1.321660&0.809520\\
 7&>3&3.342&2.539&2.122326&1.052235\\
 7&3 &2.609&2.354&1.644864&0.971840
\end{array}
\]
Both breakpoints lie in \((1,4)\) in each row. To verify the
entries by \eqref{eq:localintegral}, we extract powers of two
from the arguments of the logarithms. For \(1\le x\le2\), putting
\(y=(x-1)/(x+1)\) gives
\begin{equation}\label{eq:locallog}
 0\le\log x-2\sum_{k=0}^{15}\frac{y^{2k+1}}{2k+1}
       \le\frac{2y^{33}}{33(1-y^2)} .
\end{equation}
The same calculation gives the bounds in the increment estimate.
The script \file{integrals.py} in~\cite{Data} checks the gains by integrating the lower envelope directly.

For \(\ell>3\) the table gives \((J_0+J_1)/4>hg_h\). At \(3\)
the loss on the half above \(1,-1\) contributes at most \(5/72\)
and the correction on the short quarter contributes \(1/8\)
to the mean gain. Each row for \(3\) gives
\[
             hg_h+\frac5{72}-\frac18-\frac{J_0+J_1}{4}
                   <\frac5{36}.
\]
For \(m>h\) take \(w_j+(m-h)a_j\) on the two quarters.
Equation~\eqref{eq:localincrement} increases the mean gain by
at least \((m-h)T_X\), proving both assertions.
\end{proof}

For \(h>7\) the same loss estimates hold at the unramified odd
primes. Indeed if \(m=v(A)>0\), then \(m\ge h\), so that
\(7g_7+(m-7)T_X\ge mg_h\). If \(v(A)=0\) the target is independent
of the rate.

\subsection{The inert prime above two}
\begin{lemma}\label{lem:two5}
At \(v\mid2\) the loss is at most \(1/6\) at each rate \(g=g_h\).
\end{lemma}
\begin{proof}
Since \(u^2-u-1=0\) and \(2u-1\) is a unit, the polynomial rule
gives integral \(\partial u\). By localization the derivative of any
integral element of \(K\) at this prime is integral. Factoring out a
power of \(2\) gives \(v(\partial\log x)\ge-1\) for \(x\in K^\times\).
We also have \(v(\partial i)\ge-1\).

Suppose first that \(v(A)=0\). Take \(T=t\) or \(1/t\) with
\(v(T)\ge0\). If all terms are units then \(T^4\not\equiv1\)
modulo the maximal ideal and \(v(\partial T)\ge-2\) by the
fourth-power equation. Otherwise \(v(T)=m/4\ge1\), where \(m\)
is the positive term valuation, and
\(v(\partial T)\ge m/4-3\ge-2\) by logarithmic differentiation.
Thus \(1\pm T\) are units in both cases. For
\(r_0=U^3=\eta i(1+T)/(1-T)\), \(\eta=\pm1\), we have
\[
 (1-T)\partial r_0-\eta(1+T)\partial i
              -(r_0+\eta i)\partial T\in\OO_{\mathbb C_2}.
\]
Since \(v(r_0+\eta i)=1\), we have \(v(\partial r_0)\ge-1\).
This holds for \(\partial U\) and for the derivative in the
weight-zero chart. The paired test gives \(\mathcal O_2(1)=-1/6\)
and \(\delta_v=0\).

Now let \(m=v(A)>0\), so \(m\ge4\). Lift the zero root of
\[
            z+3z^2+4z^3+2z^4=-A/(8C)
\]
by Hensel's lemma and put \(t_0=1+2z\). Then \(t_0^4=1-A/C\)
and \(v(z)=m-3\). The polynomial derivative in \(z\) is a unit and
the right side has integral derivative. Thus \(\partial z\) is
integral. Factoring out \(z\) gives \(v(\partial\log z)\ge-1\).

For \(t=t_0,-t_0\) take \(V=1/U,U\), respectively.
Then \(V^3=\pm iz/(1+z)\), \(v(V)=(m-3)/3\), and
\(v(\partial V)\ge (m-3)/3-1\ge-2/3\). The paired test gives
zero and \(\delta_v=1/3\). For \(t=\epsilon i t_0\), \(\epsilon=\pm1\),
we have \(v(1\pm t)=1/2\), so \(\delta_v=1/6\), and
\[
 U^3+\epsilon=-2z\,\frac{i(1+z)-\epsilon z}{1+2z(1+z)} .
\]
The numerator and denominator of the fraction are units with
derivative valuations at least \(-1\). Thus \(v(U^3+\epsilon)=m-2\)
and \(v(\partial\log(U^3+\epsilon))\ge-1\). In particular
\(\partial U\) is integral by the polynomial rule for \(U^3+\epsilon\). The three roots of \(\omega^3=-\epsilon\)
are distinct on reduction. Factoring the cubic shows that the
unique factor of positive valuation has valuation \(m-2\)
and logarithmic derivative valuation at least \(-1\).
The flag formula~\eqref{eq:flagformula} gives \(c=m-2,d=m-3\).
Starting at \((c,d,w)=(1,0,0)\), use the increments
\eqref{eq:localincrement} on these quarters. The mean corrected
gain is at least \(1/4+(m-3)T_X\). Thus the loss is at most
\(4g-1/4-T_X<1/6\).
\end{proof}

\subsection{The ramified prime above five}
\begin{lemma}\label{lem:five}
At \(v\mid5\) the loss is at most \(1/4\) at each rate \(g=g_h\).
\end{lemma}
\begin{proof}
Here \(\pi^2=5\) and \(v(\pi)=1/2\). The polynomial rule gives
\(v(\partial\pi)\ge-1/2\). Each element integral at the prime has
derivative valuation at least \(-1/2\) by localization.
Removing powers of \(\pi\) gives \(v(\partial\log x)\ge-1\)
for \(x\in K^\times\). Positive term valuations are at least two.

When \(v(A)=0\), choose \(T=t\) or \(1/t\) integral. If \(T\) is
a unit, \(T^4\) is a local unit of \(K\), so \(v(\partial T)\ge-1/2\).
Otherwise \(v(T)\ge1/2\) and the logarithmic derivative gives
the same estimate. As \(T^4\not\equiv1\), the equation of \(U^3\)
has unit right side with derivative valuation at least \(-1/2\).
The same holds for the derivative in the integral chart. The
isolated test yields \(J_j(0,-1/2,0)=-1/4\).

If \(v(A)=m>0\), differentiation of \(t^4=1-A/C\) gives integral
\(\partial t\) since \(v(\partial(A/C))\ge m-1\).
In the factorization of \(t^4-1\) the three unit factors have
integral derivatives. The remaining factor has valuation \(m\)
and logarithmic derivative valuation at least \(-1\).
On the two branches near \(1,-1\), the integral choice of \(V\)
has \(v(\partial V)\ge m/3-1\ge-1/3\), giving gain at least
\(-1/6\). On the other branches we have \(c=m,d=m-1\) as in
Lemma~\ref{lem:oddloss}. Incrementing from \((1,0,0)\) gives
mean gain at least \(-1/12+(m-1)T_X\). The loss is at most
\(2g-T_X+1/12<1/4\).
\end{proof}

\subsection{Uniform and individual bounds}
Define
\[
 C_K=0.368+\tfrac7{18}\log3-0.31891+\tfrac16\log2+\tfrac14\log5,
 \qquad F_n(H)=\frac{H/12+C_K}{g_n}.
\]
\begin{proposition}\label{prop:cap}
For each term of exponent \(n\), \(L_n<F_n(H)\), where \(L_n\)
denotes its individual term height. If all three exponents are at
least \(h\), then
\[
 H<\frac{C_K+g_h\log u}{g_h-1/12}.
\]
In particular \(H<43.656\), \(e^{2H}<2^{126}\), and \(n\le57\)
for each exponent.
\end{proposition}
\begin{proof}
The local degrees above each rational prime sum to one. Apply
\eqref{eq:height} with Lemmas~\ref{lem:oddloss}, \ref{lem:two5}
and~\ref{lem:five}, first to an arbitrary term and then to the
choice in Lemma~\ref{lem:common}. For \(h=4\) the bound is less
than \(43.656\). If \(n\ge58\), then the norm of the corresponding
base is at least four and we would have
\[
 (7g_7+51T_X)\frac{\log4}{2}
       \le g_n L_n <43.656/12+C_K,
\]
contrary to the reverse strict numerical inequality.
All numerical bounds use directed rational estimates as in
\eqref{eq:locallog}. See \file{initial/height\_checks.py}.
\end{proof}

\section{The first exclusions}\label{sec:red}
Write \(N=N_{K/\Q}\) and arrange the exponents as \(a\le b\le c\).
We test whether the sum or difference of two selected powers can be
a unit multiple of the remaining power, called the target. We allow
both signs in every ordering. Proposition~\ref{prop:cap} gives the
following upper bounds with \(e^{2H}<2^B\). In the last column \(x^e\)
stands for either selected power.
\[
\begin{array}{cccccl}
 \text{Range}& H<& B&\text{Target exponent}&
 \text{Target norm}< &\text{Selected powers}\\ \midrule
 a=4,\ b\ge8&43.656&126&4&2^{125}& e\ge8,\quad |N(x^e)|<2^{118}\\
 a=5,\ b\ge7&38.471&112&5&2^{110}& e\ge7,\quad |Nx|<39600\\
 a=b=6&36.189&105&\ge6&2^{104}& e=6,\quad |Nx|<148000\\
 a\ge6,\ b\ge7&36.189&105&\ge6&2^{104}& e\ge7,\quad |Nx|<24500
\end{array}
\]
Here and below norm bounds refer to absolute values. In each of the
last three rows the target norm bound also holds for the selected
terms, since the rates are nondecreasing. The bounds follow by
substituting the indicated lower exponent limits in \(F_n\).
\subsection{Representatives and relative units}\label{sub:reps}

For \(x=m+nu\) we have \(N(x)=m^2+mn-n^2\). Multiplication by a sign and a
power of \(u\) gives a unique representative in this orbit with
\[
              \sqrt{|N(x)|}\le x_+<u\sqrt{|N(x)|}.
\]
The lower bound amounts to \(x_+\ge |x_-|\), or \(n\ge0\) and \(2m+n\ge0\). The
upper bound means the lower condition fails for \(x/u=(n-m)+mu\). Both
coefficients are bounded in absolute value by \(3\sqrt{|N(x)|}\), by the sum
and difference of the embeddings. We enumerate this rectangle and test the
conditions exactly. The program \file{initial/sqrt5\_pairs.cpp} uses
\(m\ge-\lfloor n/2\rfloor\), including the boundary. It keeps all exponents
up to \(B\) and nonunit bases satisfying the bounds. Equal entries share a
nonunit divisor and two entries of even norm share the unique prime over
2. These pairs are omitted.

For the chosen entries write \(x^e=u^{s_x}X\), \(y^f=u^{s_y}Y\) with \(X,Y\)
reduced. Unit changes in the original bases give a relative shift
\[
 k\equiv s_y-s_x\pmod{\gcd(e,f)} .
\]
The target, up to a common unit and sign, is \(X\pm u^kY\). Since the two
selected ranges within each row agree we may exchange them and take
\(k\ge0\). At \(k=0\) one ordering suffices. In the product \(\overline X u^kY\)
the absolute value at the positive embedding is at most \(e^{2H}\), as it
multiplies terms at opposite embeddings and the common unit cancels in
absolute norm. Reduction gives a lower bound \(u^{k-1}\sqrt{|N(X)N(Y)|}\).
With \(l_X=\lfloor\log_2|N(X)|\rfloor\) and \(l_Y\) analogously, \(u^3>4\)
implies
\[
             k\le1+\left\lfloor3(2B-l_X-l_Y)/4\right\rfloor .
\]

The absolute norm of the target must be a power of an integer at least two. We test
\[
 N(X)+(-1)^kN(Y)\pm S_k,\qquad S_k=\operatorname{Tr}(\overline X u^k Y).
\]
For the step \(j=\gcd(e,f)\), put \(L_j=\operatorname{Tr}(u^j)\). The numbers
\(L_j\) start at 2 and 1 and follow the Fibonacci recurrence. The two
conjugates of \(u^j\) give
\[
 S_{k+2j}=L_j S_{k+j}-(-1)^j S_k.
\]
All these norm tests use arithmetic modulo \(2^{128}\). The smaller of a
residue and its negative is the exact absolute value for a true target,
since the target is smaller than \(2^{125}\) in every row. Larger values
could cause extra candidates but cannot hide a solution. The fourth-power
row uses congruences and an exact integer fourth root by bisection. Thus
no list of fourth powers is needed. The fifth-power row uses congruences
and a sorted list. For exponent at least six, every integer power in the
specified bound is tabulated. The preliminary hash filter is followed by
binary search.

To compute a reduced power, we multiply by the base and reduce by \(u\) at
each step. Before each reduction the magnitudes at both real places are
below \(u^2 2^{59}\) from the chosen term bounds. The corresponding linear
coordinate operations fit signed 128-bit integers, as does computing the
norm of a reduced power. Integer target powers are capped by division
before multiplication.

Finally the columns \(x,ux,y,uy\) in the integral basis \(1,u\) generate the
ideal \((x,y)\) as a lattice. If \(x=m+nu\) and \(y=r+su\), the gcd of their six
minors is
\[
       \gcd(N(x),N(y),ms-nr,m(r+s)-ns).
\]
Indeed multiplication by \(u\) has determinant \(-1\) and \(u^2=1+u\). This gcd must be one in a primitive solution.

\subsection{Reduction to 93 signatures}
The four rows above give the following counts in order. An entry
is a reduced base together with its exponent. The number of tests
includes both signs.
\[
\begin{array}{crrr}
\text{Target exponent}&\text{Entries}&\text{Signed norm tests}&\text{Coprime hits}\\ \midrule
4&19\,190&12\,231\,430\,496&0\\
5&27\,205&20\,207\,708\,418&0\\
\ge6&63\,711&22\,565\,262\,300&0\\
\ge6&16\,900&7\,105\,417\,010&0
\end{array}
\]
The number of representatives of norm magnitude \(n\) is the number
of ideals of norm \(n\), since \(R\) is principal. It equals
\(\sum_{j\mid n}\chi_5(j)\) for the quadratic character modulo \(5\),
by counting powers of the prime ideals over each rational prime.
This checks the list sizes independently in \file{initial/sqrt5\_counts.py}.

For each exponent \(n\) choose a divisor \(d\ge4\) minimal under divisibility
and replace the base by its \((n/d)\)th power. This preserves the term,
height, nonunit condition and prime support. The reduced exponents are
\[
 \mathcal E=\{4,5,6,7,9,11,13,17,19,23,29,31,37,41,43,47,53\}.
\]
Indeed, if a composite integer has no proper divisor at least four,
then both factors in every nontrivial factorization are \(2\) or \(3\).
The only possibilities are \(4,6\) and \(9\). We may apply
the four exclusions above to the reduced triple. Its first two
exponents must be \((4,4),(4,5),(4,6),(4,7),(5,5)\) or \((5,6)\).
The third ranges over \(\mathcal E\) from the second exponent onwards,
giving \(17+16+15+14+16+15=93\) possibilities.

We regroup these triples as follows. In the table the order of the
three exponents is immaterial and \(r\) lies in \(\mathcal E\).
In particular \((4,5,5)\) is counted with two fifth powers and
\((4,5,6)\) with the fourth and sixth powers.
\[
\begin{array}{lccr}
\text{Powers}&\text{Restriction}&\text{Section}&\text{Count}\\ \midrule
(4,4,r)& r\ge4&\ref{sec:quartic}&17\\
(4,6,r)& r\ge5&\ref{sec:quartic}&16\\
(5,5,r)& r\ge4&\ref{sec:fifth}&17\\
(4,7,r)& r\ge7&\ref{sec:mixed}&14\\
(5,6,r)& r\ge6&\ref{sec:mixed}&15\\
(4,5,r)& r\ge7&\ref{sec:last}&14\\ \midrule
&&\text{Total}&93
\end{array}
\]

\section{Two fourth powers or a fourth and a sixth power}\label{sec:quartic}
We treat \(x^4\pm y^4=\pm z^r\) and \(x^4\pm y^6=\pm z^r\).
The condition \(H<43.656\) alone gives \(4^r\le |Nz|^r<2^{126}\),
hence \(r\le62\). We record the slightly larger calculation for this
bound, which adds \(59,61\) to \(\mathcal E\). The second equation
with \(r=4\) is covered by the first with \(r=6\).
\subsection{The auxiliary field}
Use the field \(F=K(i)\). The coprime quadratic discriminants \(5,-4\) give
\(\mathcal O_F=R[i]\) and discriminant \(400\). Its Minkowski bound is
\(30/\pi_{\rm circ}^2<4\) and there are no prime ideals of norm \(2\) or \(3\),
so \(\mathcal O_F\) is principal. The ideal \((1+i)\) is the unique prime over
\(2\), of norm \(4\) and ramification index \(2\) over \(K\). The roots of unity
are exactly \(\mu_4\). Indeed the three quadratic subfields are generated by
\(\sqrt5,i,\sqrt{-5}\), excluding roots of orders \(3,8,12\), and the field is
biquadratic, excluding orders \(5,10\). These exclusions exhaust the
possibilities with Euler totient at most four.

For a unit \(v\) of \(F\), \(v/\bar v\) is a root of unity by Kronecker's
theorem, where the bar is complex conjugation. If \(v/\bar v=\pm i\), then
\(v/(1\pm i)\) belongs to \(K\) and has order \(-1\) at \((1+i)\), impossible by
ramification. Thus every unit is \(i^j\) times a real unit.

\subsection{Enumeration in the auxiliary field}

\label{sub:inF}Put \(n=N_{F/\mathbb Q}D\) for \(0\ne D\in R[i]\), and write
\[
 D=\frac{a+b\sqrt5}2+i\frac{c+d\sqrt5}2,\quad
 a\equiv b,\quad c\equiv d\pmod2.
\]
Let \(s=a^2+c^2+5(b^2+d^2)\) and \(h=2(ab+cd)\). The squared complex
magnitudes \(d_\pm^2\) are \((s\pm h\sqrt5)/4\) and \(16n=s^2-5h^2\).
Multiplication by a power of \(u\) puts \(d_+/d_-\) in \([u^{-1},u]\). Since
\((u^2-1)/(u^2+1)=1/\sqrt5\), this gives
\[
      5|h|\le s,\qquad s^2\le20n.
\]
For a limit \(n\le m\) it suffices to enumerate the integers in the
ellipsoid \(a^2+c^2+5(b^2+d^2)\le\sqrt{20m}\) and retain the indicated
parity, balance and norm conditions.

In both applications the real and imaginary coefficients of the linear
form being recovered may be interchanged or negated, and both conjugates
over \(\mathbb Q\) may be tested together. All the tests are invariant under
common multiplication of those coefficients by a real unit. Multiplication
of \(D\) by \(i\) and complex conjugation allow \(a\ge c\ge0\). The conjugation
changing \(\sqrt5\) to \(-\sqrt5\) then allows \(b\ge0\). The case \(a=c=0\) makes
\(D\) divisible by \(\sqrt5\), impossible by coprimality of the recovered
coefficients. The factor \(1+i\), when present, is carried by complex
conjugation to an associate differing by a power of \(i\). Thus no extra
rotations are needed.

\subsection{The difference of fourth powers}

Write \(x^4-y^4=\pm z^r\). The factors \(x-y,x+y,x+iy,x-iy\) are pairwise
coprime away from \(2\) in \(F\), by the differences of the distinct fourth
roots of unity. The order of \(x+iy\) at \((1+i)\) is zero unless \(x\equiv
y\bmod 2R\). In this latter case \(y\) is odd, and \((x-y)+(1+i)y\) has order
exactly one. Consequently, up to real units and powers of \(i\),
\[
 x+iy=(1+i)^tD^r,\qquad t\in\{0,1\},\qquad n\text{ odd}.
\]
Here and below such displays suppress the stated unit factors. At each
real place \(x_\sigma^2+y_\sigma^2\le2M_\sigma^{1/2}\), so \(4^t
n^r\le4e^H<2^{65}\).

The enumeration of Subsection~\ref{sub:inF} in \file{quartic\_common.py}
permits \(n=1\). It retains coprime coefficients of absolute norms greater
than one, and requires \(|N(x^4-y^4)|\) to be an \(r\)th power greater than
one and less than \(2^{126}\). There is exactly one norm hit, represented by
\(r=4\), \(x=41\), \(y=12\sqrt5\). In fact
\[
  41^4-(12\sqrt5)^4=2\,307\,361=7^4\cdot31^2.
\]
At any prime over the unramified prime \(31\) the order is two.
Multiplication by a unit or a change of sign cannot make this a fourth
power. This also disposes of the sum when \(r=4\), since a sum of nonzero
fourth powers is positive at both embeddings and one can rearrange
\(x^4+y^4=z^4\) into a difference.

\subsection{Sums of powers}

Write \(A=x^2\) and \(B=y^2\) or \(y^3\), so \(A^2+B^2=\pm z^r\), with \(r\ge5\). If
\(A\equiv B\bmod 2R\), both are odd, and \(A^2+B^2=2B^2+4w\) for some \(w\in R\)
has order one at \(2\), impossible. Otherwise \(A+iB\) and \(A-iB\) are coprime,
since a common prime would lie over \(2\). We obtain, up to units,
\[
                  A+iB=D^r,\qquad 1<n^r=|Nz|^r<2^{126},
                  \qquad n\ \text{odd}.
\]
An odd norm \(n>1\) must be at least \(5\), so only \(r\le54\) requires enumeration.

\file{quartic\_sums.cpp} implements the enumeration of
Subsection~\ref{sub:inF} with \(n\le\lfloor(2^{126})^{1/r}\rfloor\). For the
two coefficients of \(D^r\) the absolute norms must be two squares or a
square and a cube, all greater than one. Both assignments of square and
cube are allowed. This gives \(2160\) hits, of which \(1511\) have coprime
coefficients.

Here is the additional necessary ideal test used by
\file{quartic\_check.py}. If \(w=a+bu\) is a unit times an \(e\)th power, let
\(g=\gcd(a,b)\). For \(p\ne5\) the order of \(p\) in \(g\) equals the minimum of
the prime ideal orders of \(w\) above \(p\), because \(p\) is unramified.
Removing all powers of \(5\) from \(g\) must therefore leave a perfect \(e\)th
power. For two squares, the signed norms must also have the same sign,
since the real unit multiplying both coefficients is common and \(N(-1)=1\).
Applying these tests leaves no candidates. The coprimality test throughout
uses the index of the lattice spanned by \(A,uA,B,uB\), computed by the gcd
of its two-row minors. For \(A=a+bu\), \(B=c+du\) it is the gcd of
\(NA,NB,ad-bc,a(c+d)-bd\).

\subsection{A fourth power minus a sixth power}

Here \(A=x^2,B=y^3\), \(L=A-B\), \(J=A+B\), and \(LJ=\pm z^r\) with \(r\ge5\).
Common prime divisors lie above \(2\). If \(L,J\) are both even then \(A,B\) are
odd and the smaller of their two factor orders is one since \(L+J=2A\). The
other order is congruent to \(r-1\) modulo \(r\). In particular the two orders
cannot both be one. After interchanging factors if needed,
\[
 L=\eta_1 2^{t_1}D_1^r,\qquad J=\eta_2 2^{t_2}D_2^r,\qquad
 (t_1,t_2)\in\{(0,0),(1,r-1)\}.
\]
Here \(\eta_i\) are real units, \(D_i\in R\), and \(D_i\) is odd for \(t_i=0,1\).
For either factor, \(4^{t_i}|ND_i|^r\le4e^H<2^{65}\) by the same archimedean
estimate as for the difference of fourth powers. The second case therefore
requires \(r\le33\).

Put \(P_\sigma=\max(|A_\sigma|,|B_\sigma|)\). Since \(P_+P_-\le e^H\), we may
multiply both \(A,B\) by a common unit so that \(1/u\le P_+/P_-\le u\). Each
conjugate of both \(L,J\) then has modulus at most
\(2\sqrt{u\,2^{63}}<8\cdot10^9\). The tests of norms and coprimality are
unchanged.

\file{quartic\_minus46.cpp} lists each \(D_i=(a+b\sqrt5)/2\) up to units
using the same balance as in Subsection~\ref{sub:inF} with \(c=d=0\). This
time \(n=|ND_i|^2\), so if \(|ND_i|\le m\) we use \(s^2\le20m^2\) and \(5|h|\le
s\). We allow \(a\ge0\) and either sign of \(b\), with \(b>0\) for \(a=0\). Since
\(m\le8192\), \(|b|\le100\) suffices. For each resulting \(2^t D_i^r\), the code
finds one unit multiple fitting the conjugate bounds, then steps by \(u\)
and \(u^{-1}\) until the bounds fail. Such a multiple exists by balancing
its two absolute values, since its absolute norm is at most \(2^{65}\) and
\(\sqrt{u\,2^{65}}<8\cdot10^9\). The permissible exponents are an interval,
as one absolute value increases geometrically while the other decreases.
Signs of factors merely interchange or negate the half-sum and
half-difference.

All pairs with equal reductions modulo \(2R\) are formed. A repeated entry
up to sign would force \(A\) or \(B\) to vanish. We test whether the two
absolute norms of the half-sum and half-difference are a square and cube
greater than one in either order. All \(7114\) norm hits are nonprimitive.
This excludes the remaining differences.

\subsection{Arithmetic checks}
The driver \file{quartic\_check.py} checks each norm hit with integer
arithmetic and repeats the sum search for \(r\ge7\) in Python.
The C++ square and cube roots are corrected in both directions by
integer comparisons.
For the sums, both complex absolute values of \(D^j\) for \(0\le j\le r\) are
at most \(u^{r/2}2^{126/4}<2^{51}\), since \(r\le54\). Coordinates in \(1,u\) of
the real and imaginary parts have magnitude at most this bound by solving
the two embedding equations. For the difference computation the balanced
\(D_i\) give absolute values of \(2^t D_i^j\) at most \(u^{r/2}2^{65/2}<2^{55}\)
for \(0\le j\le r\le62\). Stepping to the initial fitting unit multiple
reduces the larger magnitude until a fitting pair is found. The final step
out of the allowed interval multiplies a magnitude by at most \(u\). These
estimates leave room for products and sums in signed 128-bit arithmetic.
In the final half-sum tests the factors' coefficients fit in signed 64-bit
integers, with the norms and root comparisons evaluated in 128 bits.

\section{Two fifth powers}\label{sec:fifth}
Absorb the relative sign in a base and write
\(X^5+Y^5=\pm Z^r\). The key feature of \(K\) is the factorization
of the quartic cyclotomic form into two totally positive factors.

\subsection{The three factors}

Write \(\pi=\sqrt5\), \(u'=1-u\), \(q=2+u\), \(q'=2+u'\), and put
\[
 \begin{aligned}
 D&=X+Y,\\
 F_1&=X^2-uXY+Y^2=D^2-qXY,\\
 F_2&=X^2-u'XY+Y^2=D^2-q'XY .
 \end{aligned}
\]
Since \(u+u'=1\) and \(uu'=-1\), we have \(DF_1F_2=X^5+Y^5\). Both \(F_i\) are
totally positive since \(|u|,|u'|<2\). Also \(qq'=5\), \(q=u\pi\) and
\(q'=\pi/u\).

A prime dividing \(XY\) cannot divide any of the factors. The formulas for
\(F_1,F_2\) and their difference \(-\pi XY\) now show that the factors are
pairwise coprime away from \((\pi)\). Put \(c=1\) if \(\pi\mid D\) and \(c=0\)
otherwise. For \(c=1\) we have \(\operatorname{ord}_{\pi}F_i=1\) since the two
summands \(D^2\) and \(-q_i XY\), where \(q_1=q\) and \(q_2=q'\), have orders at
least two and exactly one. For \(c=0\) both orders are zero. Consequently
\begin{equation}\label{eq:fifthfact}
 D=\pi^{(r-2)c}\eta d^r,\qquad
 F_1=q^c\theta_1 V_1^r,\qquad F_2=(q')^c\theta_2 V_2^r,
 \qquad \pi\nmid V_1V_2 .
\end{equation}
Here \(\eta,\theta_i\) are units. Indeed \(\operatorname{ord}_\pi
D=r\operatorname{ord}_\pi Z-2c\), and for \(c=1\) this is at least \(r-2\). All
remaining ideal exponents are multiples of \(r\).

Every prime ideal dividing \(V_i\) has norm congruent to one modulo five.
Indeed the residue of \(-X/Y\) is a fifth root of unity distinct from one,
since the prime is away from \(5\) and does not divide \(D\). In particular
\(|N(V_i)|\equiv1\pmod5\).

\subsection{Size bounds and the large exponents}

Let \(P_\sigma=\max(|X_\sigma|,|Y_\sigma|)\) at the two embeddings.
Primitivity implies \(P_+P_-\le e^{2H/5}\). Multiply \(X,Y\) by a common unit
so that \(D_+>0\) and
\[
             u^{-1}\le P_+/P_-<u .
\]
This changes the ratio by a power of \(u^2\) and leaves its product \(P_+P_-\)
unchanged. All ideal conditions in \eqref{eq:fifthfact} are preserved. The
element on the right of the equation may acquire a unit factor, which
these conditions allow.

Since \(H/5<8.7312<\log6250\) and \(u<5/3\), both
\(P_\sigma<6250\sqrt{u}<8192\). For the logarithm one can use
\(6250=2\cdot5^5\), \(\log2>0.69314\) and \(\log5>1.60943\). We obtain
\begin{equation}\label{eq:fifthbox}
             |D_\sigma|<2^{14},\qquad 0<(F_i)_\sigma<2^{28}.
\end{equation}
The second inequality uses \((F_i)_\sigma\le(2+|u_\sigma|)P_\sigma^2\) or the corresponding inequality with \(u'\).

For \(r\ge17\), \(c=1\) would force \(|N(D)|\ge5^{15}>2^{28}\). If \(c=0\), a
nonunit \(V_i\) would have a prime divisor of norm at least \(11\) since \(6\)
is not a prime power. Then \(N(F_i)\ge11^{17}>2^{56}\). Thus both \(F_i\)
would be units. But at each real embedding
\[
              (F_1F_2)_\sigma\ge\tfrac12 P_\sigma^4 .
\]
To see this, divide by the larger fourth power and use \((1+t^5)/(1+t)\) on
\([-1,1]\) with its limiting value at \(-1\). On \([0,1]\) the quotient is at
least \(1/2\) and on \([-1,0]\) it is at least one. Hence \(N(F_1F_2)\ge
|N(X)|^4/4>1\), a contradiction.

For \(4\le r<17\) we may take a divisor minimal among the divisors at least
four and replace \(Z\) by the corresponding power. This preserves the terms,
height and primitivity. It suffices to check \(4,5,6,7,9,11,13\). Both
calculations below also check every larger reduced exponent through \(57\)
as a consistency test.

\subsection{First exact enumeration}

In \file{fifth\_verify.py} we use the basis \(1,u\). For \(x=a+bu\) write
\(N(x)=a^2+ab-b^2\) and \(T(x)=2a+b\). The formulas
\eqref{eq:fifthfact}--\eqref{eq:fifthbox} give two lists of elements \(h
u^k v^r\). For \(D\) take \(h=\pi^{(r-2)c}\) and \(B=2^{14}\). For \(F_1\) take
\(h=q^c\) and \(B=2^{28}\). Choose \(v\) in
\[
 \sqrt{|N(v)|}\le v_+<u\sqrt{|N(v)|},\qquad
             0<|N(h)|\,|N(v)|^r<B^2 .
\]
The first condition says \(v_+\ge |v_-|\) while \(v/u\) fails this inequality.
In the integral basis it is \(b\ge0\), \(2a+b\ge0\), excluding \(a\ge0\) and
\(2b-a\ge0\) together. The sum and difference of the embeddings bound both
coefficients by \(3\sqrt{|N(v)|}\). Only the \(F_1\) list requires
\(|N(v)|\equiv1\pmod5\).

Both \(h_+\ge1\) and \(|h_-|\ge1\). Also \(v_+\ge1\) and \(|v_-|>1/u\). Since
\(u^3>4\), the loop \(-r-42\le k\le42\) contains every possible unit shift.
The choice of sign is fixed by the positive first embedding. For
\(|N(x)|<B^2\) the inequalities \(|x_\pm|<B\) are equivalent to
\(B^2+N(x)>B|T(x)|\), by multiplying \(B\pm x_+\) and \(B\pm x_-\) with matching
signs. Positive norm is additionally required for \(F_1\).

For every pair \((D,F_1)\), write \(F_1-D^2=i+ju\). Its divisibility by \(\pi\)
requires \(i+3j\equiv0\bmod5\). Since \(q'/q=2-u\), the other factor is
determined by
\begin{equation}\label{eq:fifthrel}
          F_2=D^2+(2-u)(F_1-D^2).
\end{equation}
We retain a pair only if \(N(F_2)=5^c k^r<2^{56}\) for some integer \(k\ge1\).
Each such pair has \(i=j=0\), forcing \(XY=0\) by the defining identity for
\(F_1\).

\subsection{Second exact enumeration}

The separate program \file{fifth\_independent.py} represents
\(v=(a+b\sqrt5)/2\) with \(a\equiv b\bmod2\). It takes
\(\sqrt{|N(v)|}/u<v_+\le\sqrt{|N(v)|}\). This is \(v_+>0\), \(ab\le0\),
\((a+5b)(a+b)>0\), from comparing the absolute embeddings of \(v\) and \(uv\).
Again \(|a|,|b|\le3\sqrt{|N(v)|}\) by the embedding sums and differences.
Starting from \(\pi^{(r-2)c}v^r\) or \(\pi^c v^r\), the program divides by \(u\)
until the second embedding has magnitude at least \(B\). It then multiplies
by \(u\) until the first reaches \(B\), keeping precisely the elements in the
required box. All embedding comparisons use signs of integers and
comparisons of squares.

For the two quadratic factors this gives a common list \(S\), since \(q,q'\)
differ from \(\pi\) by units. We require only \(\pi\nmid v\), equivalent to
\(5\nmid a\), in addition to the size and positivity conditions. Thus we may
omit the prime-order test. We test the exact identity
\[
                     D^2+u^{-1}F_1\in uS,\qquad F_1\in S ,
\]
which follows by multiplying \eqref{eq:fifthrel} by \(u\). Every hit again gives \(F_1=D^2\).

\subsection{The results of the two enumerations}
Both computations include the larger reduced exponents as a check.
The last row before the total combines \(r\in\mathcal E\), \(r\ge17\).
\[
\begin{array}{crrrr}
r &\text{First pairs}&\text{Second pairs}&\text{Hits in each}&
        \text{Hits with }XY\ne0\\\midrule
4&6\,936\,052&13\,859\,244&365&0\\
5&575\,323&1\,145\,455&175&0\\
6&117\,720&231\,978&110&0\\
7&39\,414&76\,632&81&0\\
9&10\,647&19\,481&56&0\\
11&4\,966&8\,546&50&0\\
13&2\,802&4\,294&44&0\\
\ge17&16\,810&18\,286&410&0\\ \midrule
\text{Total}&7\,703\,734&15\,363\,916&1\,291&0
\end{array}
\]
In each case we obtain \(XY=0\), contrary to the nontriviality of the
solution.

\section{The families with exponents \texorpdfstring{\((4,7,r)\) and \((5,6,r)\)}{(4,7,r) and (5,6,r)}}\label{sec:mixed}
Write the powers as \(z^h,x^f,y^r\) with \((h,f)=(4,7)\) or \((5,6)\)
and \(f\le r\le57\). We use all the integer exponents in this range.
\subsection{Using the three height inequalities together}
Put \(P_n(H)=\exp(2(F_n(H)-H))\). Each \(P_n\) decreases strictly with
\(H\) since \(g_n>1/12\). Also \(P_h\ge P_f\ge P_r\). The normalized products
in Lemma~\ref{lem:common} are less than the corresponding \(P_n\).
If \(P_h<1\) the largest terms at the two places must differ.
After a permutation the products are \(a,b,(1-a)(1-b)\).
For some permutation \((i,j,k)\) of \((h,f,r)\) we have
\[
 a<P_i,\qquad b<P_j,\qquad (1-P_i)(1-P_j)<P_k .
\]
It follows that \(P_h+P_f+P_r>1+P_iP_j\ge1+P_fP_r\). In particular
\[
                P_h>(1-P_f)(1-P_r)\ge(1-P_f)^2 .
\]
Thus \(H<H_0\) for any \(H_0\) at which \(P_f<1\) and \(P_h<(1-P_f)^2\).
The following bounds are evaluated at \(H_0\), with \(2H_0<B\log2\).
\[
\begin{array}{cccrcr}
(h,f)&H_0&P_h<& (1-P_f)^2>&B& |Nx|\le\\ \midrule
(4,7)&41.552&0.97724&0.97743&120&75\,523\\
(5,6)&37.4295&0.63772&0.63786&108&200\,660
\end{array}
\]
For \(n=f,r\) take an integer \(m_n\) with \(2F_n(H_0)<n\log(m_n+1)\).
The base norm is then at most \(m_n\). All the bounds in
\file{mixed\_caps.h} satisfy \(m_n^n<2^{114}\). The script
\file{mixed\_bounds.py} verifies these inequalities with rational
bounds as in \eqref{eq:locallog}, bounding \(\exp(-x)\) for \(x>0\)
from above by the reciprocal of the degree \(22\) Taylor polynomial
of \(\exp x\).

\subsection{Pairs and shifts}
Reduce the bases as in Subsection~\ref{sub:reps}, then write
\(x^f=u^{s_x}X\), \(y^r=u^{s_y}Y\), with \(X,Y\) reduced. Thus
\(0\le s_x<f\), \(0\le s_y<r\). We require
\[
 W=X\pm u^kY,\qquad k\equiv s_y-s_x\pmod{\gcd(f,r)}
\]
to be a unit times an \(h\)th power. Here both signs of \(k\) are needed.
Write \(l_X=\lfloor\log_2|NX|\rfloor\) and define \(l_Y\) similarly.
One of the two opposite products has magnitude at least
\(u^{|k|-1}\sqrt{|N(X)N(Y)|}\), and both are at most \(e^{2H}\).
Using \(u^3>4\), we get
\[
 |k|\le1+\left\lfloor\frac{3(2B-l_X-l_Y)}4\right\rfloor\le181.
\]
Group the first list by \(s_x\bmod\gcd(f,r)\) and sort within each
group by \(l_X\). For a fixed second entry and group, its smallest
\(l_X\) gives the full interval to search for \(k\). For each admissible
\(k\), take all entries in that group satisfying
\[
 l_X\le2B-l_Y-\left\lceil4\max(0,|k|-1)/3\right\rceil .
\]
Test both signs of the second term, also when \(f=r\).

\subsection{Residue tests}
For each prime in the row indexed by \(h\), both roots of
\(T^2-T-1\) and \(-1\) are \(h\)th powers modulo that prime.
These conditions, including splitting and primality, are checked
in \file{mixed\_pairs.cpp}.
\[
\begin{array}{ccc}
h&\text{First three primes}&\text{Last three primes}\\ \midrule
4&521,769,809&1009,1049,1289\\
5&211,281,421&461,521,691
\end{array}
\]
It follows that \(W\) must reduce to an \(h\)th power, possibly zero,
under each of the twelve substitutions. For each of the first six
substitutions and each residue \(b\) store the set of indices of \(X\)
for which \(X+b\) is an \(h\)th power. Take \(b\) to be the corresponding
image of \(\pm u^kY\), using \(u^{-1}=u-1\) for negative shifts.
Intersect the six sets with the allowed prefix using bit masks,
then check the remaining substitutions directly.

Finally we require the absolute norm of \(W\) to be the \(h\)th power of
an integer greater than one and the index of \((x,y)\) to be one.
Use the norm formula in Subsection~\ref{sub:reps} modulo \(2^{128}\),
which recovers the absolute norm of every actual target since \(B\le120\).
Bisection below \(2^{31}\) or \(2^{23}\) suffices for the fourth or fifth
root, respectively. The initial powers are reduced after each
multiplication. The magnitudes before reduction are at most
\(u^2 2^{57}\), so the coefficients are smaller than \(2^{60}\) in
absolute value. The coordinate products and norms fit in signed
\(128\)-bit integers.

The counts include ordered pairs for equal exponents.
The rows marked \(\mathcal E\) restrict to the reduced exponents.
\[
\begin{array}{ccrrrr}
(h,f)&r&\text{Signed tests}&\text{After 3 primes}&\text{After 6}&
\text{Coprime hits}\\ \midrule
(4,7)&7\text{--}57&64\,417\,421\,314&16\,175\,583&37\,270&0\\
(5,6)&6\text{--}57&211\,230\,012\,804&16\,242\,868&88\,007&0\\
(4,7)&\mathcal E&29\,296\,825\,232&7\,377\,641&34\,655&0\\
(5,6)&\mathcal E&193\,944\,888\,722&15\,004\,622&87\,616&0
\end{array}
\]
The separate calculation \file{mixed\_counts.py} takes
\((a+b\sqrt5)/2\) as coordinates, forms the powers exactly and
only then reduces them. It reproduces the list sizes and counts
the permissible shifts in each residue class independently of the
sieve. The individual rows are recorded in \file{mixed\_results.csv}.

\section{The remaining fourteen signatures}\label{sec:last}
Let \(x^4,y^5,z^r\) be the powers with \(r\in\mathcal E\), \(r\ge7\).
The individual bounds are particularly useful here because the
fifth-power list is large. There is also a restriction on the common
unit in the fourth-power test, which we retain at every prime.

\subsection{Bounds and representatives}
The sum of the three normalized products is at least one. This is
clear if the same term is largest twice and otherwise the sum is
\(1+ab\) in the notation of Lemma~\ref{lem:common}. Therefore
\[
  1<P_4(H)+P_5(H)+P_r(H)\le P_4(H)+P_5(H)+P_7(H).
\]
The right side is less than \(0.994055\) at \(H=41.72\). Monotonicity
and Proposition~\ref{prop:cap} give
\[
 H<41.72,\quad e^{2H}<2^{121},\quad
 |Ny|\le10\,600\,000,\quad |Nz|^r\le2^{114}.
\]
The rational comparisons in \file{pair45\_check.py} use the series
above with \(26\) terms for the logarithm and degree \(27\) for the
exponential.

Reduce \(y,z\) as in Subsection~\ref{sub:reps}. We may further assume
\(|z_+|/|z_-|\le u\). Indeed the reduced ratio \(t\) is in \([1,u^2)\).
If \(t>u\), conjugate the whole equation and reduce again, replacing
\(t\) by \(u^2/t\). Since \(u+u^{-1}=\sqrt5\), the additional condition
is exactly
\[
  \operatorname{Tr}(z^2)^2\le5|Nz|^2,\qquad
  \operatorname{Tr}(z^2)=2a^2+2ab+3b^2\quad(z=a+bu).
\]
The number of nonunit representatives up to norm \(m\) is
\(\sum_{j\le m}\chi_5(j)\lfloor m/j\rfloor-1\).
For the reduced \(z\) list we count conjugation orbits.
An invariant ideal has equal orders on conjugate split primes.
It is therefore \((s)\) or \((s\sqrt5)\) for a positive rational integer
\(s\), with norm \(s^2\) or \(5s^2\). Half the sum of the total count and
the invariant count gives the orbit count. The two boundary ratios
\(1,u\) are exactly the fixed cases. These formulas reproduce the
\(4\,562\,360\) choices of \(y\) and \(19\,340\) choices of \((r,z)\).

\subsection{Bounding the relative unit}
Keep \(Y=y^5\) without reducing it and let \(Z\) be the reduced associate
of \(z^r\). A solution requires, for some \(k\in\Z\) and some \(v\in R\),
\begin{equation}\label{eq:lasttest}
            W=Y\pm u^k Z=\pm u^j v^4,\qquad j\in\{0,1,2,3\}.
\end{equation}
Indeed we can divide through by the unit multiplying \(Y\) and absorb
a multiple of four in the remaining unit exponent into \(v\).
We allow every relative shift \(k\) within the bounds below.

Let \(l_Z=\lfloor\log_2|NZ|\rfloor\) and \(D=\max(0,k-5,-k-1)\).
The positive magnitudes of \(Y\) and \(Z\) at the first embedding are
\(\sqrt{|NY|}u^\alpha\) and \(\sqrt{|NZ|}u^\beta\), respectively, with
\(0\le\alpha<5\), \(0\le\beta<1\). Thus the larger opposite product
has magnitude \(\sqrt{|NY\,NZ|}u^{|k+\beta-\alpha|}\), at least
\(\sqrt{|NY\,NZ|}u^D\). It is bounded above by \(e^{2H}\). Since
\(\log_2u>0.69\), this implies
\[
      10\le5\log_2|Ny|\le 242-l_Z-1.38D=:A_k.
\]
For each \((r,z)\) and each sign, step in both directions from zero
until \(A_k<10\), counting zero once. Impose the additional bound
\(|Ny|\le2^{\lceil A_k/5\rceil}\). This gives \(7\,473\,488\) signed
choices of \((r,z,k)\), each to be paired with its allowed \(y\) list.

\subsection{One unit exponent for all residue tests}
For \(m=41,16,3,5\) form in \(R/mR\) the four sets
\[
             \{\pm u^j t^4:t\in R/mR\},\qquad 0\le j<4 .
\]
For a fixed \(j\) the image of \(W\) must lie in the indicated set for
every \(m\). We reject a pair if both summands vanish in a quotient,
since they then have a common prime divisor. We also test both roots
of \(T^2-T-1\) at each prime in the following two groups.
\[
\begin{array}{rl}
\text{I}&89,241,281,401\\
\text{II}&449,521,569,601,641,761,769,809,\\
 &881,929,1009,1049,1129,1201,1249,1289
\end{array}
\]
Each prime is \(1\) modulo \(8\), so \(-1\) is a fourth power. For each
root \(b\) the substituted value must lie in \(b^j\F_p^4\), including
zero. If both summands vanish under one substitution then the pair
is again nonprimitive. Throughout, \(j\) is fixed across all tests,
as required by \eqref{eq:lasttest}.

The program \file{pair45.cpp} groups the first list by \(Y\bmod41\)
and then by \(Y\bmod16\). It orders each group by \(|Ny|\).
For each \(j\) and each signed choice it visits all compatible groups,
intersecting the masks for \(3,5\) and the eight substitutions in
group I in blocks of \(64\) entries. Only indices within the norm
bound are retained. This gives \(319\,675\) records for group II,
where the substitutions are checked directly.

All unit shifts are computed modulo the relevant moduli. For the
first tests one may use
\(M=16\cdot41\cdot3\cdot5\cdot89\cdot241\cdot281\cdot401\),
where \(402M<2^{63}\). The unreduced fifth powers have coefficients
of magnitude below \(2^{66}\) since their embeddings are bounded by
\(u^5(10\,600\,000)^{5/2}\). Their norms need not be formed in
machine arithmetic. As in Section~\ref{sec:mixed}, the reduced
powers \(Z\) and their norms fit in signed \(128\)-bit arithmetic.

\subsection{The last six records}
Write \(y=a+bu\) and \(z=c+du\). Let \(\epsilon\) denote the sign of
the second summand of \(W\). The following are all the records
after group II. The ideal index is
\(I=\gcd(Ny,Nz,ad-bc,a(c+d)-bd)\).
\[
\begin{array}{rrrcrrrr}
(a,b)&(c,d)&r&\epsilon&k&j&I&(p,t)\\ \midrule
(866,315)&(29,5)&11&-&-4&3&961&(31,19)\\
(-315,866)&(160,33)&7&-&-7&3&29\,791&(31,13)\\
(-104,797)&(-49,141)&7&-&-1&0&24\,389&(29,24)\\
(-104,797)&(-49,141)&7&+&6&2&24\,389&(29,24)\\
(109,40)&(36,1)&7&-&1&1&1\,331&(11,8)\\
(109,40)&(36,1)&7&-&6&3&1\,331&(11,8)
\end{array}
\]
Every index exceeds one. For a direct check, the last column gives
a common prime ideal \((p,u-t)\). In each row \(p\) is prime and
\[
       t^2-t-1\equiv a+bt\equiv c+dt\equiv0\pmod p .
\]
The map \(u\mapsto t\) therefore sends both bases to zero in
\(\F_p\). Thus \((y,z)\ne R\) in each case, which
is impossible for a primitive solution.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:cap} and Section~\ref{sec:red} give the
\(93\) possible signatures for a nontrivial primitive solution
in nonunits. Sections~\ref{sec:quartic}--\ref{sec:last} exclude them all.
A maximal ideal containing the proper ideal \((x,y,z)\) therefore
gives the required common prime divisor.
\end{proof}

\subsection{Verification of the finite calculations}\label{sec:verification}
We give the programs, the bounds and the results of the searches
in the Zenodo supplement~\cite{Data}. From the directory
containing \file{replay.py} one runs the following commands.
\begin{quote}\small
\begin{verbatim}
python3 -B verification/reproduce.py
python3 -B verification/reproduce.py --full
\end{verbatim}
\end{quote}
The first command checks the numerical inequalities, the counts of
representatives, the relative unit ranges in Section~\ref{sec:mixed}
and the six common prime ideals in Section~\ref{sec:last}.
The second command also repeats the finite searches and compares
their outputs with the recorded results. It requires a C++17 compiler
supporting \(128\)-bit integers.

There are \(\binom{56}{3}=27\,720\) unordered triples of exponents
between \(4\) and \(57\), with repetitions allowed. For each triple
we replace each exponent by its least divisor greater than or equal
to four and arrange the resulting exponents in increasing order.
There are \(\binom{19}{3}=969\) resulting signatures. The four
cases of Section~\ref{sec:red} account for \(876\) of these.
The file \file{coverage.csv} lists the other \(93\) signatures
and the argument used for each one. Both commands check that every
triple is accounted for exactly once under this choice of divisors.

For Proposition~\ref{prop:localtest} we refer to the Lean file
\file{CheckFive.lean}. In the namespace \file{OrderTriple},
the theorem \file{boundFive} gives \(L\le\Phi_X\) and
\file{numericFive} gives
\(L<-0.31891\). The hypothesis requires, for every prime \(M\),
a realization of the local conditions in a field of degree at most
\(DM\), with total local gain minus height at least \(L\).
In the proof of Proposition~\ref{prop:localtest} we take
\[
       L=\sum_\ell\sum_{v\mid\ell}n_vg_v\log\ell-h_G(P_U),
       \qquad D=[E:\Q].
\]
The formalization includes the deduction of the splitting condition
from the equations of the cover. We give the realization of the
local conditions and the averaging argument in
Sections~\ref{sec:height} and~\ref{sec:local}. These arguments and
the computations in Sections~\ref{sec:red}--\ref{sec:last} are
separate from the Lean verification.



\begin{thebibliography}{99}

\bibitem{DG}
Darmon, Henri and Granville, Andrew.
\href{https://doi.org/10.1112/blms/27.6.513}{On the equations \(z^m=F(x,y)\) and \(Ax^p+By^q=Cz^r\)}.
Bull. London Math. Soc. 27 (1995), no.~6, 513--543.

\bibitem{Li}
Li, Youhua.
\href{https://hexagonmath.org/pdf/2612.11654v1}{Primitive solutions of the Beal equation over the Gaussian integers}.
Hexagon 2612.11654v1 (2026).

\bibitem{GB}
Li, Youhua and the GaussianBeal contributors.
\href{https://github.com/YouhuaLi/GaussianBeal/tree/719b7f6f288bddcec147124d3399641a7f5cd02a/src/Conjectures/Erdos/Oai14OrderTriple}{GaussianBeal, \texttt{Oai14OrderTriple}}.
Lean sources, revision \texttt{719b7f6f288b}.
See also the \href{https://github.com/YouhuaLi/GaussianBeal/blob/719b7f6f288bddcec147124d3399641a7f5cd02a/SOURCES.md}{source history} for the contributions of the Goldbach proof library and OpenAI.

\bibitem{MS2}
Mok, Chung Pang and Sahoo, Satyabrat.
\href{https://hexagonmath.org/2701.02495v1}{Beal's conjecture over \(\Q(\sqrt2)\)}.
Hexagon 2701.02495v1 (2027).

\bibitem{AH}
OpenAI.
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/paper.pdf}{Absolute spectral height inequalities on the projective line}.
Preprint, December 14, 2026.

\bibitem{B}
OpenAI.
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Beals-conjecture-and-primes-of-order-three-December-14-2026/paper.pdf}{Beal's conjecture and primes of order three}.
Preprint, December 14, 2026.

\bibitem{Data}
Mok, Chung Pang and Sahoo, Satyabrat.
\emph{Computational supplement to Beal's conjecture over \(\Q(\sqrt5)\)}.
Zenodo, version~1.0.0 (2027).
DOI~\href{https://doi.org/10.5281/zenodo.25919337}{10.5281/zenodo.25919337}.

\end{thebibliography}
\end{document}